\documentclass[11 pt]{article}
\usepackage[margin=1 in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,graphicx,xcolor}
\usepackage[hidelinks]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newcommand{\C}{\mathcal C}\newcommand{\W}{\mathcal W_2}
\newcommand{\T}{\mathcal T_2}\newcommand{\E}{\mathcal E}
\newcommand{\dist}{\operatorname{dist}_{\infty}}

\title{Global stability and transition maximizers\\for ternary Boolean compression}
\author{Robert Barritz\\\small Prepared with substantive AI assistance}
\date{Manuscript, edition 4,21 October 2026\\[-2pt]\small DOI: \href{https://doi.org/10.5281/zenodo.23551138}{10.5281/zenodo.23551138}}
\begin{document}\maketitle
\begin{abstract}
We study how far a nearly hardest ternary Boolean response can lie from the set of hardest responses with the same total cost. The approximation class consists of two independent hidden stars, with nonnegative unary and pair costs. For unrestricted source networks and for sources of treewidth at most two, we determine the complete uniform-distance stability curves. The curves have several linear regimes, plateaus and jumps. We classify every maximizing response at five unrestricted-source transitions, including a transition from isolated points to triangles and one with two cubes of maximizers. We also identify all terminal maximizers and prove a sharp quantitative rigidity bound near that endpoint. Short analytical arguments recover the complete hardest-input families and their interval projections. Both global value curves have analytical capacity proofs. Selected equality and transition classifications retain finite rational proof covers with separately supplied exact readers. The exact distance and width-two recognition theorems from the companion papers are explicit premises.
\end{abstract}
\paragraph{Status and human assessment.} These are AI-assisted candidate results, below AIM-R's established-status threshold. No human mathematician has examined this work. The author has read the project as a non-specialist; this is not mathematical validation. No proof-assistant formalization is claimed. The linked support record separates written proof, exact computation and AI review. 
\tableofcontents

\section{The stability question}
An approximation theorem identifies the largest possible error. A stability theorem asks a second question: if an input nearly reaches that error, must its eight observable values resemble a hardest input? Locally the answer is a sharp linear bound. Globally the answer changes several times. A source with a somewhat smaller compression error can be farther from every hardest input than the local linear law predicts.

The object being approximated here is a table of absolute costs, not a probability distribution and not a table modulo additive constants. A finite Boolean network assigns nonnegative, finite real costs to nullary, unary and pair scopes. Minimizing over its hidden variables gives a function on three boundary bits. A pair scope is genuine if its mixed difference $\phi_{00}+\phi_{11}-\phi_{01}-\phi_{10}$ is nonzero; the interaction graph retains precisely these genuine pairs. Let $\C$ denote all such responses and $\W$ those having a presentation whose genuine interaction graph has treewidth at most two. Let $\T$ be the response class of two independent hidden three-arm stars: each hidden bit is joined to all three visible bits, there is no hidden--hidden or visible--visible pair scope, and nullary and unary costs remain allowed. Arbitrary two-hidden graphs are not the replacement class in this paper. Nullary and unary costs are allowed; the nonnegative convention and absolute values are retained.

Write
\[
 \Gamma(f)=\dist(f,\T),\qquad S(f)=\sum_{x\in\{0,1\}^3}f(x).
\]
For $A=\C,\W$, let $\E_A(S)$ be the inputs in $A$ with total $S$ attaining the largest $\Gamma$. Define
\begin{equation}\label{eq:problem}
 D_A(f)=\dist(f,\E_A(S(f))),\qquad
 G_A(S,t)=\max_{\substack{f\in A,\ S(f)=S\\\Gamma(f)\ge t}}D_A(f).
\end{equation}
Thus the target of $D_A$ is a set of hardest \emph{inputs}. It is not $\T$, and a nearest member of $\E_A$ is not a best compressed replacement. The condition in (\ref{eq:problem}) is a superlevel condition. Replacing it by $\Gamma=t$ changes plateau classifications.

The statements use real finite costs. For rational $S,t$ and rational free parameters, every construction is rational and every asserted value is attained in the rational model as well. A filled triangle or cube describes its rational points in that model. The filled sets are taken over the reals; in the rational model they mean only their rational points, which need not be closed as subsets of real space. At $S=0$ only the zero table and threshold zero occur. We henceforth assume $S>0$ and $t\ge 0$. Thresholds above the maximal $\Gamma$ are infeasible, rather than assigned value zero.

\subsection{What is new and what is imported}
The companion compression paper\cite{compression} supplies width-two recognition and nonnegative constructions. The approximation paper\cite{capacity} supplies the exact two-star distance. This paper studies distance \emph{to the maximizers of that error}, a different optimization problem. Its proposed contributions are the two complete phase diagrams, selected complete maximizing sets and their nearest-target sets, and terminal rigidity. General polyhedral error bounds, graphical-model geometry and rational linear certificates are established methods, not claimed as inventions here.

In valued-constraint terminology, $\C$ is the ternary part of the expressive closure of the specified nonnegative finite unary and binary cost language: costs are added and auxiliary variables are minimized out\cite{cjz,algebraic}. We keep their absolute values and do not enlarge the language by arbitrary signed constant shifts. The factorwise operations in Lemma\ref{lem:majority} use the same preservation principle as polymorphism and multimorphism methods: an inequality valid for each factor remains valid under summation and minimization. Their factor-two inequality uses nonnegativity; it is not being identified with a balanced fractional-polymorphism identity valid after arbitrary shifts.

The two-star topology is also that of a restricted Boltzmann machine with three visible and two hidden bits. Minimizing its hidden affine branches is the min-plus analogue of the tropical RBM parameterization studied by Cueto, Morton and Sturmfels\cite{cms}. The sign convention and our nonnegative absolute-cost restrictions matter; we do not identify the entire statistical model, its tropical variety and this cost class.

Seigal and Mont\'ufar\cite{seigal} describe the six pieces of a related binary graphical model and study divergence maximizers. Their statistical normalization and divergence objective differ from our absolute-cost, uniform-distance problem. Supermodular cone decompositions\cite{sonthalia} and polyhedral stability theory\cite{hoffman} provide further context. These comparisons delimit the claim; the dated bounded literature audit in the support is not a proof of priority.

\subsection{Proof roadmap}
First, local majority operations give necessary inequalities for every source, regardless of its size. A short slack calculation then gives all hardest inputs. Their nearest-point problem becomes three intervals and one sum constraint. These intervals explain the geometry and produce a finite list of affine expressions for distance. To prove a global upper bound we choose the target zero and, in the width-two case, a distinct capped root, then distribute the required mass among three intervals. Source inequalities guarantee that both the lower mass and the available room fit. Complete analytical notes supply every branch. Preserved rational linear covers give a second upper proof and retain a separate role in selected equality classifications: equality in their identities restricts a maximizing source to a few planes, and elementary interval calculations remove the excess portions and identify every nearest target. Literal networks prove attainment throughout the remaining sets.

\section{Coordinates and the published premises}
Use even roots $e=(000,011,101,110)$ and their complements $\bar e_i=e_i\mathbin{\mathrm{xor}}111$. Put
\[
 a_i=f(e_i),\quad b_i=f(\bar e_i),\quad E=\sum_i a_i,\quad O=\sum_i b_i,\quad c_i=a_i+b_i.
\]
Complementing one bit interchanges the parity banks, so we can choose $E\le O$. Cube symmetries mean only permutations of the three bits and independent bit flips: there are 48, not all permutations of the eight entries.

A \emph{majority table} is a nonnegative table satisfying the eight neighbor inequalities $f(x)\le\sum_{y\sim x}f(y)$. For a visible pair, form its two conditional mixed differences $f_{00 z}+f_{11 z}-f_{01 z}-f_{10 z}$, $z=0,1$. The pair switches strictly when their product is negative, and is nonswitching otherwise, including zero. The companion characterization says that $\T$ is exactly the majority tables with at least one nonswitching pair (\cite{compression}, Lemma 12.3, Theorem 13.1 and Lemma 13.3; summarized in \cite{capacity}, Section 2). Every source is a majority table by Lemma\ref{lem:majority}. Hence positive error forces all three pairs to switch strictly. Their six oriented face gaps share the cheaper parity: each complementary pair of gaps sums to $O-E$, so in the orientation $E\le O$ they are all positive. In paired coordinates these are exactly $c_i+c_j-E>0$.

We state the precise remaining imported results used below. The majority inequalities are Lemma 12.2 of\cite{compression}. For a majority table of positive error, the uniform specialization of the weighted box-distance theorem (ACAP-01) in\cite{capacity}, Section 2, equations(10)--(11), gives
\begin{equation}\label{eq:gamma}
 \Gamma(f)=\min_{i<j}\max\left\{0,\frac{b_i+b_j-a_k-a_l}{4},
 \frac{b_i-a_k-a_l}{3},\frac{b_j-a_k-a_l}{3}\right\},
\end{equation}
where $\{k,l\}$ is the complementary pair of indices. Positive error entails $c_i+c_j>E$ for all pairs. This formula is used on responses and on the necessary source regions appearing in the finite proof. It is not an assertion that every table in those regions has a network realization.

Theorem 12.13 and Lemma 12.12 of\cite{compression} say that a strictly switching majority table is in $\W$ exactly when some center $r$ satisfies
\begin{equation}\label{eq:center}
 \sum_{j\ne r}\max(0,b_j-a_r,b_r-a_j)\le E-2 a_r.
\end{equation}
The sufficiency is constructive, including the weak face conditions needed by its construction. The real-cost completion lemma of\cite{capacity}, Section 2, justifies using both companion descriptions for finite real costs. Our uses of the theorem have positive error. These two imported theorems are not reproved by the certificate readers.

\section{Elementary source inequalities}
\begin{lemma}\label{lem:majority}
Every $f\in\C$ satisfies $f(x)\le\sum_{y\sim x}f(y)$, $E\le 2 O$ and $O\le 2 E$. In the orientation $E\le O$ this implies
\begin{equation}\label{eq:necessary}
 a,b\ge 0,\qquad E\le O\le 2 E,\qquad c_i\le E.
\end{equation}
If $f\in\W$ has positive error, also $c_i\ge O-E$ for every $i$.
\end{lemma}
\begin{proof}
Choose minimizing complete assignments at the three neighbors of $x$ and take their coordinatewise majority. Its boundary is $x$. On a pair scope the two majority bit values each occur at least twice, so they occur together in at least one of the three assignments. The nonnegative cost of the majority cell is therefore at most the sum of the three input costs. Sum over scopes and minimize. The neighbor opposite $e_i$ excludes exactly $a_i$, giving $a_i+b_i\le E$; the other orientation gives $c_i\le O$.

For the parity inequality choose four minimizing complete assignments over a parity bank. Form four outputs, each the majority of the other three inputs. On each visible coordinate the input column has two zeros and two ones, so the outputs give the opposite parity bank. For any pair scope, its output-cell multiplicities are at most twice its input-cell multiplicities. Here is a direct check without an optimizer enumeration. Complement either column, if necessary, so that each has at most two ones. A column of weight at most one becomes identically zero; a column of weight two becomes its complement. If both weights are at most one, the original 00 cell occurs at least twice and all four outputs are 00. If one weight is two and the other is at most one, each output cell occurs twice and its original multiplicity is at least one. If both weights are two, the balanced input histogram has equal 00/11 and 01/10 counts, so complementing both columns preserves that histogram. The unary case is the same one-column calculation; constants satisfy $4\kappa\le 8\kappa$. Nonnegative cells permit multiplication of these cellwise inequalities by their costs. Hence the opposite bank total is at most twice the chosen bank total. Interchange banks for the other inequality.

For the width-two guards, choose a center in (\ref{eq:center}). For $i=r$, summing $b_j-a_r$ on its left gives $O-b_r-3 a_r\le E-2 a_r$, or $c_r\ge O-E$. For $i\ne r$, use $b_r-a_i$ for the $i$ term and $b_j-a_r$ for the other two. This gives $O-c_i-2 a_r\le E-2 a_r$, hence the same guard. These guards are necessary; we do not use them as a sufficient recognition test.
\end{proof}

\section{All hardest inputs from one slack calculation}
\begin{theorem}\label{thm:extremizers}
The maximal compression error at total $S$ is $S/21$ on $\C$ and $S/31$ on $\W$. Every maximizing table, up to cube symmetry, has respectively
\begin{align}\label{eq:EC}
 a&=(\beta_0,\beta_1,\beta_2,9 r/2),& b&=(11 r/2-\beta_0,11 r/2-\beta_1,11 r/2-\beta_2,0),&\sum\beta_i&=5 r/2,\quad r=S/21;\\\label{eq:EW}
 a&=(\beta_0,\beta_1,\beta_2,7 r),& b&=(8 r-\beta_0,8 r-\beta_1,8 r-\beta_2,0),&\sum\beta_i&=5 r,\quad r=S/31,
\end{align}
where $\beta_i\ge 0$ and in (\ref{eq:EW}) additionally $\min\beta_i\le r$.
\end{theorem}
\begin{proof}
For $r>0$, each chart in (\ref{eq:gamma}) is at least $r$ precisely when
\[
 Q_{ij}:=b_i+b_j-a_k-a_l\ \ge\ 3 r+\min(r,b_i,b_j).
\]
Two entries $b_i,b_j<r$ are impossible because their chart is less than $r$. If every $b_i\ge r$, all six $Q_{ij}\ge 4 r$. Their sum is $3(O-E)$, hence $O-E\ge 8 r$. From $O\le 2 E$, $S\ge 24 r$. The W guards give $S=\sum c_i\ge 4(O-E)\ge 32 r$.

Otherwise relabel the unique small entry $b_3=q<r$. Put
\[
 a_i=\alpha_i\ (i<3),\quad a_3=d,\quad P=\sum_{i<3}\alpha_i,\quad
 b_i=P-\alpha_i+3 r+x_i,
\]
with $x_i\ge 0$. Let $X=\sum x_i$, $m=\max x_i$. The inequalities $O\le 2 E$ and the remaining pair charts give
\[
 A=2 d-9 r-X-q\ge 0,\qquad T=P+2 r+X-m-d\ge 0.
\]
Direct substitution gives the useful nonnegative identity
\begin{equation}\label{eq:Cslack}
 S-21 r=3 T+2 A+3 m+3 q.
\end{equation}
Consequently $S\ge 21 r$, and equality forces $T=A=m=q=X=0$. Solving gives $d=9 r/2$ and $P=5 r/2$, exactly (\ref{eq:EC}).

For W the rare guard $c_3\ge O-E$ gives
\[
 L=2 d-P-9 r-X\ge 0.
\]
Then $d=7 r+m+L+T$, $P=5 r+2 m-X+L+2 T$, and
\begin{equation}\label{eq:Wslack}
 S-31 r=7 T+4 L+(7 m-2 X)+q.
\end{equation}
Since $X\le 3 m$, equality forces $T=L=m=X=q=0$. It gives (\ref{eq:EW}) before the cap. Its rare center is impossible since $E-2 a_3=-2 r$. At an ordinary center $i$, (\ref{eq:center}) reduces to
\[
 11 r-\beta_i+(r-\beta_i)_+\le 12 r-2\beta_i,
\]
which holds exactly when $\beta_i\le r$. This proves necessity and, by the center theorem, sufficiency for W.

For C one need not invoke a characterization of all unrestricted responses. Use four independent hidden stars at the even roots. Assign off-diagonal weights $w_{i 3}=3 r/2$, $w_{3 i}=\beta_i$ for $i<3$ and all other weights zero. A grouped star with row mass $p_i=\sum_jw_{ij}$ has even response at $e_j$ equal to its allocated column and odd response at $\bar e_j$ equal to total mass minus its row mass minus that column. The construction is verified explicitly in Section\ref{sec:attainment}. Its sums are precisely (\ref{eq:EC}). Finally (\ref{eq:gamma}) gives error $r$ for both displayed families. Thus both bounds are attained and the equality lists are complete.
\end{proof}

There are eight distinguished-zero templates for C. Each is a filled triangle. The W family has three capped pieces per distinguished zero. Distinct distinguished-zero templates are disjoint: a further zero parameter is opposite $K$, whereas the distinguished zero is opposite $D<K$. Thus an extra zero does not create a duplicate orientation. This argument replaces the former imported hardest-input catalogues.

\section{Projection by intervals}\label{sec:intervals}
Normalize $S=1$. A target template has cost zero at $z$, cost $D$ at $\bar z$, and the remaining three complementary pairs are $\beta_i,K-\beta_i$ with sum $P$. The constants are
\[
\begin{array}{c|cccc}
 &D&K&P&\text{optional cap}\\\hline
 C&3/14&11/42&5/42&\text{none}\\
 W&7/31&8/31&5/31&\beta_c\le R=1/31.
\end{array}
\]
For source values $A_i,B_i$ in those pairs define $L_i=\max(A_i,K-B_i)$ and $H_i=\min(A_i,K-B_i)$. At proposed radius $\rho$, the three parameters must satisfy
\begin{equation}\label{eq:interval}
 \max(0,L_i-\rho)\le\beta_i\le H_i+\rho,\qquad\sum\beta_i=P,
\end{equation}
with the selected upper endpoint additionally capped by $R$ in W.

\begin{lemma}\label{lem:project}
The distance to this template is the maximum of
\begin{gather*}
0,\ |f_z|,\ |f_{\bar z}-D|,\quad
 -H_i,\ (L_i-H_i)/2\quad(i=0,1,2),\\
\frac{\sum_{i\in J}L_i-P}{|J|}\quad(\varnothing\ne J\subseteq\{0,1,2\}),\qquad
\frac{P-\sum_iH_i}{3},
\end{gather*}
and in W also $L_c-R$ and $(P-R-\sum_{i\ne c}H_i)/2$. The complete nearest-target set consists of the interval sections (\ref{eq:interval}) at the minimum radius over exactly those templates for which the section is nonempty and both fixed-entry errors $|f_z|,|f_{\bar z}-D|$ are at most that radius.
\end{lemma}
\begin{proof}
Each interval must be nonempty, every upper endpoint nonnegative, and the sum of lower endpoints at most $P$ and of upper endpoints at least $P$. These conditions are sufficient: begin at the lower endpoints and distribute the missing sum into the three available capacities. Expand the lower-sum condition over its seven nonempty positive subsets to obtain the displayed subset expressions. The capped interval additionally requires $L_c-\rho\le R$ and, when the cap binds, $R+\sum_{i\ne c}(H_i+\rho)\ge P$. These give the last two terms. The fixed entries give the two absolute errors. Every condition is necessary, so their maximum is exact.
\end{proof}

Expanding each $L_i,H_i$ gives 51 distinct affine forms for a C template and 57 for a capped W template, interpreted homogeneously when $S$ varies. This expansion is a convenience for finite verification. The three-interval argument, rather than a mysterious list of normals, is the mathematical reason for the formula. The nearest-target set may contain triangles and isolated points simultaneously.

\section{The complete phase diagrams}
\begin{theorem}\label{thm:curves}
Put $x=t/S$. Then $G_A(S,t)=Sg_A(x)$, where $g_C$ and $g_W$ are given below. At shared closed endpoints the two formulas agree.
\end{theorem}
\begin{center}
\begin{tabular}{ll}\toprule
C range&$g_C(x)$\\\midrule
$x=0$&$2/7$\\
$0<x\le 1/252$&$37/189-4 x/3$\\
$1/252\le x\le 1/72$&$83/420-9 x/5$\\
$1/72\le x\le 1/63$&$3/14-3 x$\\
$1/63\le x\le 17/756$&$4/21-3 x/2$\\
$17/756\le x\le 1/36$&$79/504$\\
$1/36\le x\le 5/126$&$25/126-3 x/2$\\
$5/126\le x\le 1/24$&$5/36$\\
$1/24<x\le 1/21$&$1/3-7 x$\\\bottomrule
\end{tabular}\qquad
\begin{tabular}{ll}\toprule
W range&$g_W(x)$\\\midrule
$x=0$&$17/62$\\
$0<x\le 2/589$&$27/155-24 x/5$\\
$2/589\le x\le 29/992$&$5/31-x$\\
$29/992\le x\le 1/32$&$131/992$\\
$1/32<x\le 1/31$&$1-31 x$\\\bottomrule
\end{tabular}
\end{center}
The downward right jumps have sizes $17/189$ at $x=0$ and $7/72$ at $x=1/24$ for C, and $1/10$ at zero and $25/248$ at $1/32$ for W. The distance to a fixed compact target is continuous; these jumps concern a maximum over a changing admissible set. No discontinuity of distance is asserted.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=210 cm,y=14 cm,font=\small]
\draw[->] (0,0)--(.050,0) node[right] {$x=t/S$};
\draw[->] (0,0)--(0,.30) node[above] {$G_A/S$};
\foreach \y/\label in {.1/{.1},.2/{.2}} {\draw (-.0004,\y)--(.0004,\y) node[left=3 pt] {$\label$};}
\draw[thick,blue] (.00002,.1957672)--(.003968254,.19047619)--(.013888889,.17261905)--(.015873016,.16666667)--(.022486772,.15674603)--(.027777778,.15674603)--(.03968254,.13888889)--(.041666667,.13888889);
\draw[thick,blue] (.0416668,.0416657)--(.047619048,0);
\draw[thick,red,dashed] (.00002,.1740975)--(.003395586,.15789474)--(.029233871,.13205645)--(.03125,.13205645);
\draw[thick,red,dashed] (.0312501,.0312469)--(.032258065,0);
\fill[blue] (0,.28571429) circle[x radius=.00035,y radius=.0052];
\fill[red] (0,.27419355) circle[x radius=.00030,y radius=.0045];
\fill[blue] (.041666667,.13888889) circle[x radius=.00025,y radius=.0038];
\draw[blue,fill=white] (.041666667,.041666667) circle[x radius=.00025,y radius=.0038];
\fill[red] (.03125,.13205645) circle[x radius=.00025,y radius=.0038];
\draw[red,fill=white] (.03125,.03125) circle[x radius=.00025,y radius=.0038];
\draw[blue,fill=white] (0,.1957672) circle[x radius=.00025,y radius=.0038];
\draw[red,fill=white] (0,.17419355) circle[x radius=.00025,y radius=.0038];
\draw (.03125,0)--(.03125,-.004) node[below] {$1/32$};
\draw (.041666667,0)--(.041666667,-.004) node[below] {$1/24$};
\node[blue,anchor=west] at (.037,.22) {unrestricted $\C$};
\node[red,anchor=west] at (.037,.195) {width two $\W$};
\end{tikzpicture}
\caption{The two stability curves. Solid points are included, open points are right limits. The table gives the exact rational joins; the drawing shows their global shape. The source constraint changes when an entire maximizing component ceases to meet the error threshold.}
\end{figure}

The next three sections prove the theorem in parts. Section\ref{sec:finite} explains the analytical capacity proofs and the preserved finite upper proofs for the first seven positive C rows and first three positive W rows. Section\ref{sec:attainment} gives attaining families on every row. The last rows follow analytically from the one-defect slack calculation and interval allocation; the terminal rows and their equality cases have the independent proof in Section\ref{sec:terminal}. Exact readers check all rational identities used by the finite part. They do not replace the published premises.

\subsection{A small worked example}
At $S=62,t=1$, the width-two source
\[
 f=(5,11,9,5,9,5,9,9)
\]
has $\Gamma=1$. A nearest hardest input is
\[
 h=(0,4,2,12,4,14,12,14),\qquad\|f-h\|_\infty=9.
\]
The middle W law gives $62(5/31)-1=9$. The final local line is not valid at this threshold. At this threshold other earlier lower constructions give smaller values; the interval calculation and upper proof are what certify the actual maximum. The source is supplied with a literal Sun realization, not merely with a relaxed guard certificate.

\section{Analytical capacities and the retained finite proofs}\label{sec:finite}
The source restrictions in Lemma\ref{lem:majority} are linear. The only difficulty is that $\Gamma\ge t$ and distance to a union of templates involve alternatives. We describe the finite universe before its certificates.

Sort the four $a_i$ using a parity-preserving cube symmetry. Such symmetries induce all 24 permutations of the four even roots. For C choose an index of a largest $b_i$ (four choices), and choose either the region where all $b_i\ge t$ or the identity of the unique entry below $t$ (five choices). This gives 20 closed source domains; overlaps on ties are harmless. Each domain has the nonnegative coordinates, normalization $\sum f=1$, the necessary source rows and the appropriate linear forms of $\Gamma\ge t$. The pair conditions are $Q_{ij}\ge4t$ for all six pairs in the all-large region. If index $k$ is the unique small entry, they are $Q_{ki}\ge3t+b_k$ for each $i\ne k$ and $Q_{ij}\ge4t$ for the three pairs avoiding $k$. There are 35 or 32 base inequality rows in the retained convention. They comprise the eight neighbor inequalities, both parity-total inequalities, the orientation $E\le O$, six weak $Q_{ij}\ge0$ rows, sorting of $a$, the chosen argmax-$b$ rows, the threshold interval and its square or small-entry chart rows. Nonnegativity of $f,t$ is handled by coefficient signs in Proposition\ref{prop:farkas}.

For W also impose the necessary guards $c_i\ge O-E$. Choose ordered distinct largest/smallest $b$ indices (12 choices), and distinguish the all-large and small-minimum regions. This gives 24 domains per interval. No center is guessed and the guards are not declared sufficient: proving an upper bound on this larger polyhedron proves it for every genuine source in these three rows. This relaxation is not used as a recognition theorem or as the proof of the final local W row.

Suppose a proposed upper bound is $R(t)=A-Bt$. If every target template has distance greater than $R(t)$, then in each template some affine distance form $q$ exceeds it. A common slack $s>0$ exists because the template list is finite. The alternative is encoded by
\begin{equation}\label{eq:violate}
 -q(f)-Bt+s\le-A.
\end{equation}
A proof tree chooses a template and branches over \emph{every} one of its 51 or 57 forms. A branch is either excluded by a rational linear identity or continues to another node. The reader reconstructs the source rows and forms, checks every branch index, verifies reachability and ensures that no alternative or proof record is silently omitted.

\begin{proposition}\label{prop:farkas}
Suppose a nonnegative rational combination of the branch inequalities, plus a signed multiple of $\sum f=1$, has nonnegative coefficients of $f$ and $t$, coefficient one of $s$, and right side at most zero. Then that branch has no violation with $s>0$. A certificate with coefficient zero of $s$ and a negative right side proves that the source region is empty.
\end{proposition}
\begin{proof}
The summed inequality bounds a sum of nonnegative coordinate terms plus $s$ by a nonpositive number. Hence $s\le 0$. The empty-region variant bounds a nonnegative sum by a negative number. This is rational linear algebra; no floating-point solver status is a premise.
\end{proof}

\begin{center}\small
\begin{tabular}{lrrr}\toprule
Upper region&source domains&tree nodes&rational identities\\\midrule
C first&20&26&1320\\
C second&20&44&2220\\
C third&20&29&1470\\
C fourth&20&39&1970\\
C first plateau&20&33&1670\\
C following line&20&15&770\\
C second plateau&20&10&520\\\midrule
C total&140&196&9940\\\midrule
W first&24&36&2040\\
W middle&24&37&2096\\
W plateau&24&18&1032\\\midrule
W total&72&91&5168\\\bottomrule
\end{tabular}
\end{center}
For a small actual example from the final C plateau cover, consider its all-large region and template with zero at 001. One expanded distance form is $q=-f_{001}$. Its violation row is $f_{001}+s\le-5/36$. The source rows include $-t\le-5/126$ and $t-f_{001}\le 0$. Adding all three, with multiplier one on each, gives $s\le-5/28$, excluding that alternative. This is certificate 19 in the retained zero-based convention; no normalization multiple is needed. Less immediate alternatives use the same operation with rational multipliers and the normalization row. The complete reader also checks which source row and branch each multiplier uses.

The C covers check 9996 alternatives:9890 excluded branches and 106 child links, with 50 empty source domains. W checks 5187 alternatives:5147 excluded branches and 40 child links, with 21 empty domains. Thus the count of identities includes the empty-domain identities. Separate readers reconstruct all rows and all forms; the certificate files supply rational multipliers and the finite tree. Discovery optimization is not needed to verify them. The support gives the exact records, their hashes and executable routes.

For a reader following the mathematics without inspecting every identity, the reduction is now explicit: finitely many known source regions, finitely many interval-derived alternatives, and the elementary implication in Proposition\ref{prop:farkas}. The irreducible remaining computational obligation is checking those listed identities and complete tree coverage. We do not describe this portion as a short handwritten proof or as a sample search.

\subsection{An analytical upper bound explaining the final C plateau}\label{sec:analyticalplateau}
The interval mechanism can replace a whole upper cover, not only check its identities. We give the final plateau in full because its bound also explains the cubes in Section\ref{sec:cubes}. Normalize $S=252$ and write $\tau=252t/S$, so $10\le\tau\le21/2$. The target constants are $D=54,K=66,P=30$; the radius to prove is 35.

If some $b_i\le\tau$, the one-small-entry C projection from Section 8.3 gives $D_C\le(252-21\tau)/3\le14<35$. That interval argument only needs the small-entry hypothesis; its local-range condition is needed to force the hypothesis, not to validate the projection.
Otherwise all $b_i\ge\tau$ and $c_i+c_j\ge E+4\tau$. Hence
\[
 84\le E\le126-4\tau\le86,\qquad60\le c_i\le66.
\]
For clarity, summing the three inequalities avoiding index $i$ gives $2(252-c_i)\ge3E+12\tau$, so $c_i\le252-3E/2-6\tau\le66$. Summing those incident to $i$ gives $2c_i+252\ge3E+12\tau$, so $c_i\ge3E/2+6\tau-126\ge60$.

Suppose first that some $b_i<35$. Choose the target zero there and fixed 54 opposite. Since $60\le c_i\le66$ and $b_i\ge\tau\ge10$, its opposite $a_i$ lies in $(25,56]$, so both fixed errors are strictly below 35. At each remaining beta root, the source centers give lower endpoint $(31-b_j)_+$ and upper endpoint $a_j+35$. At most two lowers are positive: three $b_j<31$, together with $b_i<35$, would contradict $O\ge166$. A single lower is at most 21, and two have sum at most $62-4\tau\le22$, since $b_j+b_k\ge4\tau$. Thus the lower sum is strictly below 30; the upper sum is at least 105 and individual intervals have slack. All interval conditions hold at a slightly smaller radius, so $D_C<35$.

We are left with all $b_i\ge35$, whence all $a_i\le31$. Choose an index minimizing $a_i$ and place the target zero there. Its two fixed errors are strictly below 35 because $a_i\le E/4\le43/2$ and $35\le b_i\le66$. The other three lower endpoints are exactly $31-a_j\ge0$; their sum is
\[
 93-E+a_i\le93-3E/4\le30.
\]
The upper endpoints $b_j+35$ have ample room, so the target exists. Equality in the distance can occur only when $E=84$ and $a_i=21$. Since $a_i$ was a minimum and the four $a$ sum 84, every $a_j=21$. This proves the plateau upper bound and its uniform-bank rigidity by interval allocation. Literal cubes attain it as shown in Section\ref{sec:cubes}.

\paragraph{Why the earlier breakpoints occur.}
The other C upper branches also have analytical capacity proofs in the linked notes \texttt{analytical\_C/}; the retained covers below supply complementary exact evidence and equality reductions. In units $S=252$, the successive sharp upper capacities are
\[
 \frac{148-4\tau}{3},\quad\frac{249-9\tau}{5},\quad
 54-3\tau,\quad48-\frac32\tau,\quad\frac{79}{2}.
\]
Their successive joins are $\tau=1,7/2,4,17/3$, namely $t/S=1/252,1/72,1/63,17/756$. The notes prove source eligibility and interval capacity on each stated range, while Section\ref{sec:attainment} gives matching networks. The intersections explain the joins only after those upper and lower arguments; intersecting lines alone would not prove a phase diagram.

\subsection{Analytical capacities for the width-two curve}\label{sec:analyticalW}
The width-two target has one extra requirement: one of its three root parameters must be small. The complete proofs in \texttt{analytical\_W/} establish all three nonlocal W upper branches without a certificate cover. We describe their common construction here, so that the numerical phase diagram has a geometric explanation as well as an exact replay route.

For the two earlier branches normalize $S=31$ and write $\tau=31t/S$, so $0<\tau\le29/32$. The target constants are $D=7$, $K=8$, $P=5$, with one root capped at $1$. The required radius is
\[
 R(\tau)=\max\{27/5-24\tau/5,\;5-\tau\}.
\]
They meet at $\tau=2/19$, giving the stated threshold $t/S=2/589$. The exact distance premise separates positive-gap sources into two algebraic domains. In the square domain all $b_i\ge\tau$ and $c_i+c_j\ge E+4\tau$. In the other domain a selected $b_k=q\le\tau$ satisfies the one-small-entry inequalities. These are necessary source conditions, not a width-two recognition test; their overlap at $q=\tau$ is allowed.

For square sources let $n_i=(c_i-8)_+$ and $L=8-R$. In either parity orientation write $(A,B)=(a,b)$ or $(b,a)$ and set
\[
 p_i=(L+n_i-A_i)_+,\qquad q_i=(L+n_i-B_i)_+.
\]
The $p_i$ are interval lower endpoints when the zero is chosen in bank $A$; choosing the zero removes its endpoint. A different index must have $p_j\le1$ to carry the cap. The source guards give such a cap in each orientation, ample upper mass, and
\[
 \omega_i=\max\{0,2L-c_i,c_i-2R\},\qquad
 \sum_i\omega_i<5,\qquad p_i>0\Longrightarrow q_i\le\omega_i.
\]
If removing an eligible largest endpoint leaves mass at most $5$, we use it. Four positive endpoints are impossible; one or two are handled by the same largest-endpoint choice. In the only remaining case there are three positive endpoints and one zero. Switch banks and choose that zero-endpoint index as the new zero: the remaining lower mass is below $5$. Since the old positive mass exceeds $5$, some other index has $p_i>\omega_i$, hence $q_i=0$, and supplies the distinct capped root. This explains why switching parity banks closes the difficult selection case. The square note proves eligibility, all overlap counts and interval room, including ties. In the one-small-entry domain, expanding the three positive-part lower endpoints gives $27$ nested-subset choices. Five elementary upper bounds control all of them by $5$; separate bounds give a cap and sufficient upper mass. The defect note supplies those inequalities. Both domains are required for the universal bound.

For the plateau normalize $S=992$, so $29\le\tau=992t/S\le31$, and use $D=224$, $K=256$, $P=160$, cap $32$ and radius $131$. For square sources the key coupled estimate is
\[
 372\le E\le380,\qquad 232\le c_i\le260,\qquad
 N=\sum_i(c_i-256)_+\le E-372.
\]
It controls the lower mass while preserving a distinct cap; if a $b_i\le131$, reverse the zero orientation. For one-small-entry sources the lower mass is at most $69$ and the capped upper mass at least $181$, leaving room for $160$. The plateau note gives each selection and endpoint argument in full. The parity source with $a_i=93$, $b_i=155$ has actual gap $31$ and target distance $131$, hence attains the entire plateau. The earlier sharp families and their common-minimizer Sun interpolations are given in Section\ref{sec:attainment} and in the notes.

These continuous proofs replace the $5168$ designated W upper records. Together with the analytical C notes, all $15108$ designated global-upper records are optional for proving the two value curves. The old records are preserved and still serve in separate equality reductions. This replacement does not remove those classification dependencies or the published distance and center premises. The threshold $t=0$ and the local range $S/32<t\le S/31$ retain their separate arguments; the plateau includes $t=S/32$.

\subsection{Extracting all equality cases}
At a threshold $t_0$, a maximizer must survive at least one branch when $s=0$. If a certificate's right side is strictly negative, or a residual $t$ coefficient makes it negative, that branch is impossible. Otherwise each source row with positive multiplier is tight and every coordinate with positive residual coefficient is zero. Exact Gaussian elimination gives the resulting affine systems. Rank is used only to describe them: a rank calculation alone is not a completeness argument. The tree's branch coverage gives completeness, and the interval calculations in Sections\ref{sec:transitions}--\ref{sec:cubes} remove excess plane points and prove attainment.

The five transition readers preserve row provenance and verify all identities in the relevant cover before extracting equality equations. They are different from an optimizer searching for plausible maximizers. The support's proof notes give the resulting equations and target constructions, including strict exclusions. Their claims remain conditional on the two published premises stated in Section 2, now with the extremizer catalogues independently derived in Section 4.

\section{Attainment and the local linear regime}\label{sec:attainment}
\subsection{A literal network behind the unrestricted families}
For each even root $e_i$ take a hidden bit $z_i$. Let $w_{ij}\ge 0$ for $j\ne i$ and $p_i=\sum_{j\ne i}w_{ij}$. Roots $e_i,e_j$ agree in exactly one visible coordinate $k$. On scope $(z_i,x_k)$ put
\[
 \phi(0,(e_i)_k)=w_{ij},\qquad
 \phi(1,1-(e_i)_k)=p_i-w_{ij},
\]
and the other two cells zero. If $x$ has Hamming distance $d$ from $e_i$ and $U$ is the allocated mass on changed coordinates, the two hidden energies are $p_i-U$ and $dp_i-U$. The same branch minimizes for every nonnegative allocation: branch 1 when $d\le 1$, branch 0 when $d\ge 2$. Summing the stars gives
\begin{equation}\label{eq:allocation}
 a_j=\sum_{i\ne j}w_{ij},\qquad
 b_j=\sum_i p_i-p_j-a_j.
\end{equation}
Thus affine interpolation of these allocations is legitimate: it has a common minimizing assignment, rather than relying on the false rule that arbitrary minima commute with interpolation. Four stars use at most four hidden bits and twelve pair tables. These are upper budgets, not a claim of minimality.

For the first four C lines take $a=(A,A,A,\alpha)$ and $b=(B,B,B,\beta)$, with
\[
 A=1/9-\alpha/3,\quad B=2/9-\beta/3,\quad\beta=6 t-\alpha.
\]
In their successive intervals choose $\alpha=0$, $21 t/5-1/60$, $3 t$, and $1/42+3 t/2$. Nonnegative allocations are $w_{ij}=t-\alpha/6$ for distinct ordinary indices, $w_{i 3}=\alpha/3$, and $w_{3 i}=1/9-2 t$. Substitution in (\ref{eq:allocation}), (\ref{eq:gamma}) and Lemma\ref{lem:project} gives the first four rows exactly.

For $1/36\le u\le 5/126$, take
\[
 A=1/42+3 u/2,\quad\alpha=11/42-9 u/2,\quad
 B=1/7+u/2,\quad\beta=5/21-3 u/2.
\]
Allocations are $w_{ij}=5/126-u/4$, $w_{i 3}=11/126-3 u/2$, $w_{3 i}=2 u-1/18$. This has $\Gamma=u$ and $D_C=25/126-3 u/2$. Its $u=1/36$ endpoint also attains the preceding plateau. The parity table $a_i=1/12,b_i=1/6$ has $\Gamma=1/24,D_C=5/36$, attaining the following plateau, using $w_{ij}=1/36$.

\subsection{Width-two families}
The first W line is attained by
\[
 a=(0,2 t,2 t,2/5-24 t/5),\quad
 b=(1/5+8 t/5,1/5-2 t/5,1/5-2 t/5,0).
\]
For the middle line use $a=(A,A,A,d)$, $b=(B,B,B,q)$ with
\[
 A=2/31+t,\ B=21/155+3 t/5,\ d=32/155-19 t/5,\ q=6/31-t.
\]
It has $\Gamma=t$ and $D_W=5/31-t$ through $t=1/32$. At $t=29/992$ this family meets the plateau value $131/992$. For larger thresholds its distance is smaller; the parity source given next attains the entire plateau. The parity source $a_i=3/32,b_i=5/32$ gives $\Gamma=1/32,D_W=131/992$. A Sun has hidden vertices $u,v,w$ forming a triangle and visible spokes $au,av,bv,bw,cw,cu$. Its four width-two bags are $uvw,auv,bvw,cuw$. The support lists its nine literal pair tables at the endpoints of these affine families and a common hidden minimizing assignment for every boundary row. Nonnegative interpolation of the cells therefore gives each entire interval at width two. Every supplied lift is evaluated on all 64 joint states. The lift files, rather than a floating membership screen, are the attainment evidence.

\subsection{Why the final local lines stop sharply}
Let $r=\Gamma(f)>0$. The square case in Section 4 has $S\ge 24 r$ for C and $S\ge 32 r$ for W. Thus $r>S/24$ or $r>S/32$ forces the one-small-entry case. Write $\epsilon=S-21 r$ or $S-31 r$. The slack identities imply a constructive same-total projection with
\begin{equation}\label{eq:local}
 D_C(f)\le\epsilon/3\quad(r>S/24),\qquad
 D_W(f)\le\epsilon\quad(r>S/32).
\end{equation}
Here are the interval-allocation details, so the constants are not hidden in a projection program.

Here $P$ denotes the sum of the three ordinary low source entries; the target parameter budget is $5S/42$ in C and $5S/31$ in W. In C put $v=d-9 r/2$, $s=P-5 r/2$, $w_i=s+x_i$. From (\ref{eq:Cslack}),
\[
0\le q\le\epsilon/3,\quad 0\le v\le\epsilon/2,\quad
-\epsilon/6\le s\le\epsilon/3,\quad 0\le w_i\le\epsilon/2.
\]
Set $R=S/21$, $\sigma=P-5 R/2=s-5\epsilon/42$, $u_i=w_i-11\epsilon/42$ and $\rho=\epsilon/3$. A nearby extremizer is obtained from
\begin{equation}\label{eq:localinterval}
 \max(0,\alpha_i+(-u_i)_+-\rho)\le\beta_i
 \le\alpha_i-(u_i)_++\rho,\qquad\sum\beta_i=P-\sigma.
\end{equation}
We have $-2\epsilon/7\le\sigma\le 3\epsilon/14$, $-11\epsilon/42\le u_i\le 5\epsilon/21$, and $\sigma-u_i=\epsilon/7-x_i$. Each interval is nonempty. The upper sum is at least $P+2\epsilon/7\ge P-\sigma$. If $\sigma\le 0$ the lower sum is at most $P$; otherwise $\sigma+(-u_i)_+<\rho$ and its sum is at most $\sum(\alpha_i-\sigma)_+\le P-\sigma$. The fixed-coordinate errors are $q\le\rho$ and $|v-3\epsilon/14|\le 2\epsilon/7$. This proves the first bound.

For W use $v=d-7 r=m+L+T$, $s=P-5 r=2 m-X+L+2 T$, $w_i=s+x_i$. Identity (\ref{eq:Wslack}) gives
\[
 q,v,w_i\le\epsilon,\quad -\epsilon\le s\le\epsilon,\quad
 2 s+X\le\epsilon,\quad L+T\le\epsilon/4.
\]
The rare root cannot be a center since $P-d=-2 r+T+m-X<0$. For an actual ordinary center $k$, let
\[
 z_k=v-\max(x_k,x_i)-\max(x_k,x_j).
\]
Its center inequality implies $\alpha_k\le r+z_k$, with $z_k\le L+T$ and $z_k\le s$. Now use (\ref{eq:localinterval}) with $R=S/31$, $\sigma=s-5\epsilon/31$, $u_i=w_i-8\epsilon/31$, $\rho=\epsilon$ and cap $\beta_k\le R$. The uncapped intervals are nonempty and have sufficient sum because $\sigma-u_i=3\epsilon/31-x_i$ and $2 s+X\le\epsilon$. The center's lower endpoint is at most $\max(0,\alpha_k-23\epsilon/31)\le R$. If the cap binds, the upper sum is sufficient since
\[
 \alpha_k-r-s+4\epsilon/31+\sum_{i\ne k}(u_i)_+
 \le 50\epsilon/31\le2\epsilon.
\]
The fixed errors are at most $\epsilon$. This proves the second bound. The displayed cap estimate follows explicitly from $\alpha_k-r-s\le z_k-s\le0$ and $(u_i)_+\le23\epsilon/31$ for each of the two uncapped indices. Every step uses an actual center only for these consequences; it does not promote the guards into a recognition theorem. For example, the uncapped table with $a_i=5S/93$ at the three ordinary roots, $a_3=7S/31$, ordinary $b_i=19S/93$ and $b_3=0$ satisfies every guard and has $\Gamma=S/31$, yet its distance to the capped W family is $2S/93$. It fails the center criterion. Thus the guards suffice for the three covered W rows, but not for the final local row or the W equality catalogue.

For sharpness set $\ell=S/3-7 r$ in C and use
\[
 a=((5 r+\ell)/6,(5 r+\ell)/6,(5 r+\ell)/6,(9 r+\ell)/2),\quad
 b=((14 r+\ell)/3,(14 r+\ell)/3,(14 r+\ell)/3,\ell).
\]
In W set $\ell=S-31 r$ and use
\[
 a=(\ell,(5 r-\ell)/2,(5 r-\ell)/2,7 r),\quad
 b=(8 r-\ell,(11 r+\ell)/2,(11 r+\ell)/2,\ell).
\]
These have minimum exactly $\ell$ and error $r$ in the stated open regimes. Every hardest input has a zero, so its distance is at least $\ell$, matching (\ref{eq:local}). C allocations and three common-minimizer Sun lifts for W are supplied in the support proof. At the excluded endpoints the parity tables have minima $2 r$ and $3 r$ respectively and distance strictly larger than the proposed local bound $r$. The strict endpoints are essential.

\section{All terminal maximizers and sharp rigidity}\label{sec:terminal}
\begin{theorem}\label{thm:terminal}
At $t=0$ every maximizing response, for either source class, is $S/2$ on the endpoints of one cube edge and zero elsewhere. There are twelve such tables; call their set $\mathcal L(S)$. Moreover
\begin{align*}
 D_C(f)&\ge 2 S/7-\delta,\quad 0\le\delta<S/28
 &&\Longrightarrow\dist(f,\mathcal L(S))\le 2\delta,\\
 D_W(f)&\ge 17 S/62-\delta,\quad 0\le\delta<3 S/124
 &&\Longrightarrow\dist(f,\mathcal L(S))\le 2\delta.
\end{align*}
Both implications hold for all $f\in\C$ with total $S$, and the constant two is sharp at every positive $\delta$ in the stated ranges. The ranges are sufficient; their maximality is not claimed.
\end{theorem}
\begin{proof}
From Lemma\ref{lem:majority}, every entry is at most $S/2$, both parity totals lie in $[S/3,2 S/3]$, and each complementary pair is at most $S/2$. Pick a largest entry $m$ in either parity bank, at $e$, and let $q=f(\bar e)$. In the target template zero at $\bar e$ and fixed $D$ at $e$, the three other entries in $e$'s bank are at most $S/3$. At most one exceeds $K$, and for W a smallest one is at most $S/6<K$, so it may receive the cap. Applying Lemma\ref{lem:project} bounds all nonfixed terms by
\[
 B_C=31 S/126<S/4,\qquad B_W=15 S/62<S/4.
\]
For clarity, the respective bounds for $-H$, half-width, lower sums of sizes 1,2,3, and upper sum are
\[
\begin{array}{c|rrrrrr}
C&5/21&11/84&3/14&5/21&31/126&5/42\\
W&15/62&4/31&16/93&20/93&64/279&25/186
\end{array}\ S.
\]
The additional W cap terms are at most $7 S/31$ and $23 S/124$. To see the sum estimates, the excesses of the complementary bank over $K$ total at most $S/2-K$: at most two entries exceed $K$, and the two possible bounds are $S/2-K$ and $2 S/3-2 K$, the former larger because $K>S/6$. For the lower sums, all three other entries together are at most $S/2$, and a two-entry sum is at most $4 S/9$ (the omitted maximum is at least half of either selected two-entry sum). These bounds substituted into the subset formula give the displayed table. Thus
\begin{equation}\label{eq:bankmax}
 D_A(f)\le\max(q,|m-D_A^0|,B_A),\qquad D_C^0=3 S/14,\quad D_W^0=7 S/31.
\end{equation}
Here $D_A^0$ denotes the fixed template entry, not the function $D_A(f)$.

Choose a global maximum $M$. Then $q\le\min(M,S/2-M)\le S/4$ and $D_A^0<S/4$. Consequently
\begin{equation}\label{eq:terminalbound}
 D_A(f)\le\max(S/4,M-D_A^0)\le S/2-D_A^0.
\end{equation}
An edge table attains this bound: whichever parity contains a target's distinguished zero, that target's opposite bank has every entry at most $D_A^0$, and one source entry is $S/2$. Literal pair costs realize every edge table in W.

For rigidity, the hypothesis and the stated range make $D_A(f)>S/4$. Equation (\ref{eq:terminalbound}) forces $f_v\ge S/2-\delta$ at some vertex $v$. The neighbor inequality implies total cost outside its closed neighborhood is at most $2\delta$. A largest entry $f_w$ in the other bank is at a neighbor of $v$: its largest neighbor has value at least $f_v/3>2\delta$, while the antipode is outside that neighborhood. Then $f_{\bar w}\le 2\delta<S/4$. Applying (\ref{eq:bankmax}) at $w$ forces $f_w\ge S/2-\delta$. All remaining entries total at most $2\delta$. Hence the edge $vw$ gives the asserted distance. Setting $\delta=0$ proves the full equality classification.

For sharpness take $p=S/2-\delta$ and $f=(p,p,0,2\delta,0,0,0,0)$. A literal width-two energy is
\[
 (S/2-3\delta)(1-a)(1-b)+2\delta(1-z)(1-a)
 +2\delta z(1-b)+2\delta zc.
\]
Minimizing $z$ gives this table. Its two entries $p$ in opposite banks force target distance at least $p-D_A^0$, and (\ref{eq:terminalbound}) matches it. Its distance to the edge set is exactly $2\delta$: the edge on those two entries attains it, while every other edge misses an entry $p>2\delta$.
\end{proof}

\section{Five transition classifications}\label{sec:transitions}
All tables in this section have $S=1$. Multiply costs, thresholds and distances by $S$ for general total. Coordinates in displayed eight-tuples are lexicographic. ``Nearest targets'' always means $\E_C(1)$. We give all components, not only one witness.

\begin{theorem}\label{thm:transitions}
At thresholds $1/252,1/72,1/63,17/756,5/126$, the C maximizing sets are precisely the cube images of the sources described in this section and Section\ref{sec:cubes}. The first two each have eight points; the third has eight disjoint triangles; the fourth has eight disjoint triangles and eight isolated points; the fifth consists of two cubes. On $0<t<1/252$ there is one eight-point orbit, represented in paired order by
\[
 a=(0,1/9,1/9,1/9),\qquad b=(6 t,2/9-2 t,2/9-2 t,2/9-2 t).
\]
\end{theorem}

\subsection{The first two point orbits}
At $t=1/252$ a representative is
\[
 (0,3/14,3/14,1/9,3/14,1/9,1/9,1/42),\qquad D_C=4/21.
\]
Its nearest targets comprise one triangle and three isolated points. The triangle uses zero at 000, with its three parameters at the opposite parity's remaining roots satisfying $\beta_i\ge 1/42$, $\sum\beta_i=5/42$. The isolated targets use zeros at 011,101,110 and are obtained by the interval rule. At $t=1/72$ a representative is
\[
 (3,15,15,7,15,7,7,3)/72,\qquad D_C=29/168.
\]
It has two target triangles and three isolated targets. For zero 000 the parameters satisfy $\beta_i\ge 1/28$, $\sum\beta_i=5/42$; zero 111 gives the full parameter simplex. Zeros 011,101,110 each give one point; all other templates are empty.

The endpoint reader for $1/252$ rechecks the original first cover and its three zero-slack branches. Eight additional endpoint faces are excluded: six require a positive $Q_{ij}\ge3t$ to vanish, and two require $a_0=b_0=0$, contradicting $Q_{0i}>0$ because $c_i\le E$. For $1/72$, among 2220 identities,2204 are strict and four give empty regions. Of the remaining equality systems, four are inconsistent, one gives a point outside the source inequalities, four describe the same family of lines and three give the stated point. The line candidates have all $a_i=1/12$, one $b_i=0$, one $b_i=5/24$, and the other two summing to $11/24$ in $[5/24,1/4]$. A target with zero at that $b_i$, opposite $3/14$ and all three parameters $5/126$ is within $11/84<29/168$ throughout every line. This strictly removes those candidates. The interval rule gives exactly the listed fibers. The support includes the first-open-interval reduction and every endpoint identity, rather than assuming an endpoint classification follows from a limit.

\paragraph{The open interval does not follow merely by taking a limit.}
For $0<t<1/252$, put $B(t)=37/189-4t/3$ and follow the complete retained weak cover at $D_C\ge B(t)$ with slack $s=-4t/3$. Of its 654 terminal identities, 651 have bound at most $-1/189<s$ and are impossible. The three zero-bound leaves, numbered 205, 406, 608 in the support, are the only candidates. On leaves 205 and 406 put $E=1/3+d$, $\alpha=a_0$, $\beta=b_0$, and $U=\sum_{i=1}^3(E-c_i)$. The rare gap constraints imply $\min r_i\le B(t)-5d/9-\alpha/9$ when $\beta\ge t$, where $r_i=(\sum_{j\ne i,\,j>0}b_j+1/7-\alpha)/3$; when $\beta\le t$ they imply a strict bound below $B(t)$. On each of these two leaves the selected terminal form is precisely $\min_i r_i$, since its omitted $b_i$ is largest; the cover path requires this form to be at least $B(t)$. Equality therefore forces $d=\alpha=0$, $\beta=6t$ and all ordinary $b_i=2/9-2t$.

Leaf 608 requires a separate bridge because its selected $r_1$ need not be the smallest $r_i$. With $x=a_2-a_1\ge0$, $y=a_3-a_2\ge0$, its exact defect identity is
\[
 \frac{37}{189}-r_1=\frac{\alpha+5d+2x+y+3Q_{01}}9.
\]
The cell $\beta\le t$ is impossible: this identity and the gap force $\alpha=3t$, $d=x=y=\beta=0$ and all three ordinary $c_i=1/3$, contradicting total one. In the cell $\beta\ge t$ it forces $\alpha=d=x=y=0$, $Q_{01}=4t$. Summing the three rare gap inequalities now gives $2\beta=\sum_{i=1}^3Q_{0i}\ge12t$, hence $\beta\ge6t$. An actual target template has just one possibly binding form, $r_3=(b_1+b_2+1/7)/3$; its other 50 forms are at most $23/126<4/21\le B(t)$. Since $b_3$ is largest, $r_3\le37/189-2\beta/9\le B(t)$. Equality gives $\beta=6t$ and all ordinary $b_i$ equal, precisely the same literal family. This completes the interior classification after undoing cube symmetry. The support's \texttt{FULL\_FIRST\_C\_INTERVAL\_PROOF.md} supplies every row and the eight classes of nonbinding forms; no rank count or limiting argument replaces this bridge.

\subsection{The triangle transition at $1/63$}
All maximizing sources in one component are
\begin{equation}\label{eq:triangle 63}
 (6,38-A_3,38-A_2,A_1,38-A_1,A_2,A_3,6)/126,
 \quad A_i\ge 11,\quad\sum_iA_i=36.
\end{equation}
The three vertices are permutations of $(11,11,14)$; the eight components have 24 vertices in total. Their error is $1/63$ and distance $1/6$.

Here the 1970 cover identities leave eleven consistent affine systems (six planes, four lines, one point). All imply the same plane: $f_0=f_7=6/126$, each other complementary pair sums to $38/126$, and the three low entries sum to $36/126$. It remains to remove plane points outside $A_i\ge 11$; this step is analytical. If $A_i>17$, a target zero at $38-A_i$ gives distance at most $\max(38-A_i,20)/126<21/126$. If all $A_i\le 17$ but some $A_i<11$, put $s=(11-A_i)/3>0$. Use zero at $A_i$ and parameters $6+s$, $17-A_j+s$, $17-A_k+s$ in units $1/126$. They sum to 15. The eight errors, in the corresponding order, are $s-21,21-s,21-s,A_i,11-A_i,s-16,s-16,-s$. Their maximum absolute value is $21-s<21$. Thus only the displayed triangle remains.

On that triangle, zero 111 contributes the full target triangle. Zero 000 gives the point with parameters $(17-A_i)/126$ at the three ordinary high roots. Each $A_i=11$ adds a point whose parameter at 111 is $6/126$ and whose others are $(17-A_j)/126$. No other template is feasible. Hence an interior source has a triangle and one isolated nearest target, an edge source a triangle and two points, and a vertex source a triangle and three points. Attainment follows from (\ref{eq:allocation}) with rare root 000, $w_{0 i}=(A_i-2)/126$, $w_{i 0}=2/126$, and ordinary $w_{ij}=1/126$.

\subsection{Triangles plus an isolated orbit at $17/756$}
One triangular component is
\begin{equation}\label{eq:triangle 17756}
 (87,436-A_3,436-A_2,A_1,436-A_1,A_2,A_3,117)/1512,
 \quad A_i\ge 127,\quad\sum_iA_i=417.
\end{equation}
Its vertices are the permutations of $(127,127,163)$. The isolated orbit has representative
\begin{equation}\label{eq:heavy}
 (207,237,237,99,237,99,99,297)/1512.
\end{equation}
All have distance $237/1512=79/504$; the triangles have $\Gamma=17/756$ and the isolated points have $\Gamma=1/36$.

The 1670 identities leave seven systems in the plane with rare values 87,117, ordinary pair sums 436 and ordinary-low sum 417, and one isolated heavy point. These seven systems are affine supersets in the same plane, not seven additional maximizing components; the explicit improvement below removes precisely the points outside $A_i\ge127$. The plane's excess is removed just as above. If $A_i>199$, a zero at $436-A_i$ gives radius at most $\max(436-A_i,231)<237$ (units $1/1512$). If all $A_i\le 199$ but some $A_i<127$, put $s=(127-A_i)/3$ and use parameters $72+s,199-A_j+s,199-A_k+s$. They sum 180 and give radius $237-s<237$. The remaining triangle has its required radius by the lower-sum interval terms; the heavy point has it because every feasible low-zero template requires three parameters at least 60, already summing to 180.

For a triangle source, zero 111 contributes the full target simplex (sum 180 in units $1/1512$); zero 000 contributes the isolated target with parameters $199-A_i$. Each $A_i=127$ adds a point with parameter 72 at 111 and the other two $199-A_j$. There are no other nearest targets. The heavy point has three full target triangles (zeros at the ordinary high roots) and four isolated targets (zeros at its low roots, each with parameters 60). Its rare-high-zero template is empty. The full interval rule verifies every assertion, including boundary overlap within a parameter simplex.

Literal allocations for (\ref{eq:triangle 17756}) are $w_{0 i}=(A_i-39)/1512$, $w_{i 0}=29/1512$, and ordinary $w_{ij}=39/(2\cdot 1512)$. For the heavy source omit the rare star and use $w_{i 0}=69/1512$, ordinary $w_{ij}=99/(2\cdot 1512)$. All are nonnegative. The eight triangle images are disjoint and miss the heavy orbit by their entry ranges. For $17/756<t\le 1/36$, nesting of the superlevel sets removes the triangles and leaves exactly the eight heavy points. Thus the whole first plateau, not only its entrance, is classified.

\section{The cube transition and second plateau}\label{sec:cubes}
\begin{theorem}\label{thm:cubes}
At $t=5/126$, every maximizing source has one parity bank identically $21/252$, and the other bank equals $B/252$, where
\begin{equation}\label{eq:cube}
 B=(42+x+y+z,42+x-y-z,42-x+y-z,42-x-y+z),\quad |x|,|y|,|z|\le 1.
\end{equation}
Both parity choices occur, giving two cubes and 16 vertices in total. Their error is
\[
 \Gamma=1/24-\max(|x|,|y|,|z|)/504.
\]
For every $5/126\le t\le 1/24$ the complete maximizing set is the same two cubes restricted by $\max(|x|,|y|,|z|)\le 21-504 t$. Every such source has exactly four isolated nearest targets, independent of its position in the cube.
\end{theorem}
\begin{proof}
The analytical plateau argument in Section\ref{sec:analyticalplateau} forces a uniform parity bank. The old 520-identity equality extraction is retained as complementary evidence, not needed for this step. In units $1/252$ let its entries be 21 and the opposite entries $B_i$, with $\sum B_i=168$. Necessary source inequalities give $B_i\le 63$. The one-sided branches in (\ref{eq:gamma}) are then at most $7/252<10/252$. Thus $\Gamma\ge 5/126$ is equivalent to $B_i+B_j\ge 82$ for every pair. Complementary pairs sum to 168, so these pair sums lie in $[82,86]$, and each entry lies in $[39,45]$.

Put $d_i=B_i-42$, so $\sum d_i=0$. The pair conditions are $|d_i+d_j|\le 2$. Setting $x=(d_0+d_1)/2$, $y=(d_0+d_2)/2$, $z=(d_0+d_3)/2$ gives exactly (\ref{eq:cube}). The minimum pair sum is $84-2\max(|x|,|y|,|z|)$; division by four and by 252 gives the stated error.

At radius 35/252, a zero can only be in the low parity bank, since every $B_i\ge 39$. For each such zero the remaining three parameter lower bounds are 10 and sum to the required 30, forcing all three parameters to 10. The opposite fixed target entry is 54 and the complementary parameter entries are 56. These four targets are feasible for every cube source and no smaller radius is possible. This proves both distance $5/36$ and the full nearest-target set.

For literal attainment put $P_i=63-B_i$ and $w_{ij}=(3 P_i+P_j-28)/(8\cdot 252)$ for $i\ne j$. These are positive since $18\le P_i\le 24$; their row sums are $P_i/252$ and columns 21/252. Formula (\ref{eq:allocation}) gives the source. Finally any maximizer at a higher threshold is a maximizer at the plateau entrance, and the error formula restricts it to the stated smaller cube. Conversely every point of that cube remains feasible and attains the plateau.
\end{proof}

The cube's surface has error exactly $5/126$; its interior has larger error. This is a concrete reason that the superlevel interpretation matters. At $t=1/24$ each cube collapses to one parity table. Immediately above it both tables are infeasible, and the final local line starts after the jump.

\section{Scope, further extensions, and assurance}
The exact supporting bundle for this edition is \nolinkurl{RT_GLOBAL_STABILITY_MAXIMIZERS_20261021_V4_SUPPORT.zip}. Its entry point is \texttt{README.md}, and its \nolinkurl{VERIFICATION_AND_REPRODUCIBILITY_REPORT.md} maps each verification route to its mathematical scope. The bundle embeds this same manuscript at \texttt{release/}; its claim matrix and artifact manifest bind the source and PDF. The paper and supporting record share DOI \href{https://doi.org/10.5281/zenodo.23551138}{10.5281/zenodo.23551138}. The support contains the frozen mathematical proof notes, finite rational covers, independent readers, source realizations, this manuscript's sources and a Verification and Reproducibility Report. It distinguishes finite proof identities from rational sample tests and from earlier AI reviews. The advertised routes use standard-library rational arithmetic; no optimization solver is required. The complete finite covers establish global bounds on continuous parameter intervals, not merely on the tested rational samples. Equality readers additionally check branch coverage, positive-multiplier equations and the ensuing plane reductions. No graph census is run or needed by these finite steps.

The exact two-star distance and width-two center theorem remain published premises. The article gives analytical proofs of the hardest-input catalogues, final C plateau and terminal rigidity. The linked analytical C notes provide continuous upper proofs for all C rows. Historical C covers remain complementary evidence and retain roles in equality classifications. The linked analytical W notes now prove all three nonlocal W upper branches by interval capacity, zero selection and parity-bank switching. All designated C and W upper covers are complementary for the value curves; selected equality and maximizer classifications retain their own finite dependencies. Frozen source notes may still call catalogue, projection or terminal facts imported: those specific dependencies are discharged by Sections 3--5 and 9 here, not by silently editing the historical notes. The two companion premises stated in Section 2 remain. We have not classified all W intermediate maximizing sources, nor all C descending-interval maximizing sets beyond the first interval and the specified transitions. We classify boundary response tables and nearest hardest-input tables, not all original factor presentations. These are worthwhile further questions, not completed claims hidden by the word ``global''.

\subsection{AI assistance and the human role}
The project was developed with substantive assistance from OpenAI GPT/Codex and Anthropic Claude systems. AI assisted mathematical exploration, proof drafting, programming, exact-check design and adversarial review. Python standard-library rational arithmetic supplies the decisive finite readers; MiKTeX produces the PDF. Optional numerical solvers were used historically to find candidates and certificate multipliers; their outputs become evidence only after the retained exact identities or literal networks are checked. Runtime and resource details belong in the supporting report, not in theorem hypotheses.

Robert Barritz directed the research questions, requested reviews, read the project as a non-specialist and controls release and corrections. No human mathematician has examined the work. AI reviews are not human review or proof-assistant formalization. The mandatory prospective exposition audit and its exact edition coverage are recorded in the support; candidate status is retained irrespective of AI agreement. AIM-R v 2.5\cite{aimr} requires that a prepared specialist be able to follow the argument and learn its central idea from the paper and public support without private discovery context. Formal or computational checks cannot waive that requirement. Corrections may be reported at \url{https://tally.so/r/XxVr7O}.


\begin{thebibliography}{9}
\bibitem{compression} R. Barritz, \emph{Sharp compression and rigidity of ternary Boolean costs: Exact nonnegative representations at treewidth two},2026. \url{https://doi.org/10.5281/zenodo.23502624}.
\bibitem{capacity} R. Barritz, \emph{Sharp approximation and capacity of ternary Boolean costs: Two independent stars, nonnegative costs, and unequal tolerances},2026. \url{https://doi.org/10.5281/zenodo.23522843}. The version-specific source binding is recorded in the support.
\bibitem{seigal} A. Seigal and G. Mont\'ufar, \emph{Mixtures and products in two graphical models}, Journal of Algebraic Statistics 9 (2018), no.1; arXiv:1709.05276. \url{https://doi.org/10.18409/jas.v9i1.90}.
\bibitem{sonthalia} R. Sonthalia, A. Seigal and G. Mont\'ufar, \emph{Supermodular Rank: Set Function Decomposition and Optimization}, arXiv:2305.14632.
\bibitem{hoffman} J. Camacho, M. J. C\'anovas, H. Gfrerer and J. Parra, \emph{Hoffman constant of the argmin mapping in linear optimization}, arXiv:2307.01034 v 2,2026.
\bibitem{aimr} R. Barritz, \emph{AI-Assisted Mathematical Research Standard (AIM-R), version 2.5},2026. \url{https://doi.org/10.5281/zenodo.23485130}.
\bibitem{cjz} D. A. Cohen, P. G. Jeavons and S. \v{Z}ivn\'y, \emph{The expressive power of valued constraints: Hierarchies and collapses}, Theoretical Computer Science 409(1) (2008),137--153. \url{https://doi.org/10.1016/j.tcs.2008.08.036}.
\bibitem{algebraic} D. A. Cohen, M. C. Cooper, P. Creed, P. G. Jeavons and S. \v{Z}ivn\'y, \emph{An Algebraic Theory of Complexity for Discrete Optimisation}, SIAM Journal on Computing 42(5) (2013),1915--1939; arXiv:1207.6692. \url{https://doi.org/10.1137/130906398}.
\bibitem{cms} M. A. Cueto, J. Morton and B. Sturmfels, \emph{Geometry of the restricted Boltzmann machine}, arXiv:0908.4425 (2009).
\end{thebibliography}
\end{document}